\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor}
\usepackage{microtype}
\usepackage[colorlinks=true]{hyperref}
\definecolor{linkblue}{RGB}{20,60,130}
\hypersetup{linkcolor=linkblue,urlcolor=linkblue,citecolor=linkblue,
  pdfdisplaydoctitle=true,bookmarksnumbered=true,
  pdftitle={The Longest Arithmetic Progression in a Complex Product Set},
  pdfauthor={Sunghyeon Jo},
  pdfkeywords={arithmetic progressions, product sets, multiplicative rank, multiplicative bases},
  pdfsubject={Arithmetic progressions, product sets and multiplicative rank}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\e}{\mathrm e}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\FC}{F_{\C}}
\newcommand{\mC}{m_{\C}}
\newcommand{\hh}{\mathcal H}
\newcommand{\I}{\mathcal I}
\newcommand{\J}{\mathcal J}
\newcommand{\Pset}{\mathcal P}
\newcommand{\point}[1]{\paragraph{#1.}}
\newcommand{\gC}{g_{\C}}
\newcommand{\gZ}{g_{\Z}}
\title{The Longest Arithmetic Progression\\in a Complex Product Set}
\author{Sunghyeon Jo\\[0.25em]
  {\normalsize QED, Georgia Tech}\\
  {\normalsize\href{https://orcid.org/0009-0006-1059-3112}{\texttt{orcid.org/0009-0006-1059-3112}}}}
\date{December 19, 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $B$ range over all sets of $n$ complex numbers. We prove that the
maximum length of an arithmetic progression in $B\cdot B=\{xy:x,y\in B\}$
is $2p_n-\Theta(p_n^{2/3}/\log p_n)$, where $p_n$ is the $n$th prime.
Every progression of length $(2+o(1))n\log n$ in such
a product set must eventually contain zero, with asymptotically equal
numbers of terms on either side. The key step is to show that the
nonzero terms of an $N$-term complex progression have multiplicative
rank at least $\pi(\lfloor N/2\rfloor)$ for all sufficiently large $N$,
with a fixed proportional improvement when zero is absent. We
prove this by bounding the rank of a matrix of valuations and
logarithms. A count of independent cubic polynomials gives the
lower bound for the correction term. The proof is unconditional.
\end{abstract}

\section{Introduction}\label{sec:intro}
Given a set $B$ of $n$ complex numbers, form its product set
$B\cdot B=\{xy:x,y\in B\}$. The factors may be equal, and $B$ may contain zero.
For example, take
\[
 B=\{0,\pm1,\pm2,3,5,7\}.
\]
Then $B\cdot B$ contains all fifteen integers from $-7$ to $7$.
The same prime $7$ serves both ends of the progression, since it can
be multiplied by either $1$ or $-1$. Similarly, $3$ supplies both $6$
and $-6$.

Write $\FC(n)$ for the greatest length of an arithmetic progression
of distinct terms in such a product set. Let $p_n$ denote the $n$th prime.
Zhelezov \cite{Z14,Z15} proved an upper bound of $O(n^{3/2})$ over
$\C$ and, assuming the generalized Riemann hypothesis, a bound of
$O_\varepsilon(n^{1+\varepsilon})$ for every $\varepsilon>0$.

\begin{theorem}\label{thm:main}
As $n\to\infty$,
\begin{equation}\label{eq:pn}
 \FC(n)=2p_n-\Theta\!\left(\frac{p_n^{2/3}}{\log p_n}\right)
       \sim 2n\log n.
\end{equation}
Let $A\subseteq B\cdot B$ be a progression of length $N\sim2n\log n$.
For all sufficiently large $n$, we have
$A=b\{-L,\ldots,R\}$ with $b\ne0$ and $L,R\sim N/2$.
If $N=\FC(n)$, then $|L-R|=O(p_n^{2/3}/\log p_n)$.
\end{theorem}

\smallskip
{\small\noindent\textit{AI disclosure.} OpenAI Codex contributed to
the mathematical arguments and literature review and generated most
of the text. The proofs can be read without running code.\par}

\subsection{Why the leading constant is two}
Write $[M]=\{1,\ldots,M\}$ and let $\pi(M)$ count the primes up
to $M$. All logarithms are natural. The example above scales up by
a factorization of Erd\H{o}s \cite[Lemma I]{Erdos}. Take the primes up
to $M$, both signs of each positive integer up to $M^{2/3}$, and zero.
Call their union $B_M$. Then
\begin{equation}\label{eq:signed}
 [-M,M]\cap\Z\ \subseteq\ B_M\cdot B_M,\qquad
 |B_M|=\pi(M)+O(M^{2/3})\sim M/\log M.
\end{equation}
To see this, let $1\le u\le M$. If $u\le M^{2/3}$ use $1\cdot u$.
If $u$ has a prime factor $p>M^{1/3}$, use $p\cdot(u/p)$.
In the remaining case multiply prime factors, with multiplicities,
until their product first reaches $M^{1/3}$. The resulting divisor
and its complementary divisor are both at most $M^{2/3}$.
In each factorization a small factor can be given either sign.
Taking $M=\lfloor c n\log n\rfloor$ for any fixed $0<c<1$ gives
$\liminf \FC(n)/(n\log n)\ge2$.

Why can arbitrary complex factors do no better? A progression through zero contains, up to scaling, the interval $[M]$
on one side, where $M$ is half the length rounded down. At least $\pi(M)$ multiplicatively independent factors are then
necessary. We will show that if a progression of the same length misses zero,
the number of independent factors must exceed $\pi(M)$ by a fixed
proportion. This forces zero into every extremal example
once $n$ is large.

\subsection{Earlier work}
Zhelezov's construction \cite[Theorem 2]{Z14} gives length
$\Omega(n\log n)$ even with positive integer factors. For those
factors he obtained the matching upper bound \cite[Theorem 1.1]{Z15}.
The complex case is Theorem 3 of \cite{Z14} and Theorem 1.2 of
\cite{Z15}. For a related question on subsets of product sets with
small additive doubling see \cite[Question 2]{Zset}.

Two distinctions are important here. First, writing the terms as
$b(j-\xi)$, we allow the shift $\xi$ to vary without restriction.
Somu \cite[Theorem 3.8]{Somu} allows complex factors and a variable
starting index $r$ in $P(r+1),\ldots,P(r+N)$ for a fixed integer
polynomial $P$ with positive leading coefficient. His theorem gives
$N=O_P(n\log n)$ when $P$ is linear. Fried and Gyarmati \cite{FG}
study integer bases of polynomial values. For a fixed algebraic
irrational shift, prime ideals dividing just one term can give a
linear rank bound \cite[Theorem 1.2 and Corollary 1.3]{Mine}.
Our argument allows even the degree of the shift to grow.

Second, the factors may be complex even when the target interval
consists of integers. For positive integer factors Zhelezov
\cite[Theorem 1.1]{Z17} proved that a progression of length $M$
requires $\pi(M)+\Omega(M^{2/3}/\log^2 M)$ factors. Pach and
S\'andor \cite[Theorem 1]{PS} obtained the matching order for $[M]$.
We use Erd\H{o}s's construction \cite[Lemma II]{Erdos} with
Chojecki's count \cite[Section 2]{Cho}. For a lower bound with
complex factors we give a cubic argument and explain the relation
to Zhelezov's sphere lemma.

\point{Plan of the proof}
Section~\ref{sec:deduction} deduces Theorem~\ref{thm:main} from
two estimates. The interval estimate in Section~\ref{sec:second}
can be read independently. Sections~\ref{sec:matrix}--\ref{sec:tails}
introduce the matrix argument and already give $\FC(n)\ll n\log n$.
Sections~\ref{sec:degree}--\ref{sec:gap} sharpen it enough to force zero.

\point{Formal verification}
Separate Lean~4 proofs cover Proposition~\ref{prop:cubic},
Lemmas~\ref{lem:max} and~\ref{lem:sparse}, and \eqref{eq:sparse-second}.
They also verify the single-row bound in Section~\ref{sec:finite}
and the algebra in \eqref{eq:localdisc}, given the valuation properties
used there. The asymptotic estimates and Theorem~\ref{thm:main}
as a whole remain outside the formalization.

\clearpage
\section{From progressions to intervals}\label{sec:deduction}

\subsection{A gap in multiplicative rank}
For a finite set $A\subset\C$, let $r(A)$ be the rank of the abelian
group generated by $A\setminus\{0\}$, ignoring torsion.
Equivalently, it is the largest size of a multiplicatively independent
subset. Nonzero numbers are multiplicatively independent if no product
of their integer powers equals one unless all exponents are zero.
In particular, distinct positive primes are independent.
If $A\subseteq B\cdot B$, then
\begin{equation}\label{eq:basic-rank}
 r(A)\le |B\setminus\{0\}|,
\end{equation}
since all nonzero products lie in the group generated by
$B\setminus\{0\}$.

For example, both $[M]$ and $[-M,M]\cap\Z$ have rank $\pi(M)$.
The primes up to $M$ are independent and generate all the
positive terms, and $-1$ has finite order. With $N=2M+1$, the second example thus has rank about
$N/(2\log N)$.

\begin{theorem}[Rank gap]\label{thm:gap}
Let $A$ be an arithmetic progression of $N$ distinct complex numbers.
For all sufficiently large $N$, uniformly in $A$,
\begin{equation}\label{eq:gap}
 0\notin A\quad\Longrightarrow\quad r(A)>0.51\,\frac{N}{\log N}.
\end{equation}
If zero is allowed, the exact minimum of $r(A)$ for all sufficiently
large $N$ is $\pi(\lfloor N/2\rfloor)$.
\end{theorem}

The precise constant $0.51$ is inessential. What matters is that it exceeds $1/2$. The bound
\eqref{eq:gap} is proved in Sections~\ref{sec:matrix}--\ref{sec:gap}.
Here is why it also gives the exact minimum.
If $0\in A$, write $A=b\{-L,\ldots,R\}$ with $L+R+1=N$
and $T=\max(L,R)\ge M=\lfloor N/2\rfloor$. On the longer side
we have $u,2u,\ldots,Tu$ for $u=b$ or $u=-b$. Dividing by $u$
shows that $[T]$ lies in the group generated by the nonzero terms.
Hence $r(A)\ge\pi(T)\ge\pi(M)$. Equality with $\pi(M)$
holds for $\{-(N-1-M),\ldots,M\}$, since $-1$ is torsion.
For progressions avoiding zero, \eqref{eq:gap} is strictly larger
than $\pi(M)\sim N/(2\log N)$.

\subsection{The cost of covering an interval}
A multiplicative basis of order two for $[M]$ is a set $C$ with
$[M]\subseteq C\cdot C$. Write $\gC(M)$ for the least size of such
a basis in $\C^\times$, and $\gZ(M)$ for the corresponding minimum
in the positive integers. Put
\[
 E(M)=\frac{M^{2/3}}{(\log M)^2}.
\]
A positive integer basis must contain every prime up to $M$.
A complex basis can avoid every prime. For instance,
$\{\mathrm i\}\cup\{-\mathrm i j:j\in[M]\}$ covers $[M]$,
where $\mathrm i^2=-1$. Every basis nevertheless generates a group
containing all the primes up to $M$, so its rank is at least $\pi(M)$.

\begin{prop}[Interval estimate]\label{prop:interval}
There is an absolute constant $c_*>0$ such that, as $M\to\infty$,
\begin{equation}\label{eq:cost}
 \pi(M)+(c_*+o(1))E(M)
 \ \le\ \gC(M)\ \le\ \gZ(M)
 \ \le\ \pi(M)+(27/2+o(1))E(M).
\end{equation}
One may take $c_*=\tfrac{3}{10}(1+3\log 5+\tfrac92(\log 5)^2)
=5.245386\ldots$.
\end{prop}

The proof in Section~\ref{sec:second} shows why products of
\emph{three} small primes force extra elements in a basis of
order \emph{two}.

\subsection{Proof of the main theorem}
Let $\mC(N)$ be the least size of a factor set whose product set
contains some progression of length $N$. Shortening a progression
or enlarging the factor set shows that
\begin{equation}\label{eq:inverse}
 \FC(n)\ge N\quad\Longleftrightarrow\quad \mC(N)\le n.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Put $M=\lfloor N/2\rfloor$. Theorem~\ref{thm:gap} and
\eqref{eq:basic-rank} give $\mC(N)\ge\pi(M)$ for large $N$.
The signed construction \eqref{eq:signed} gives a matching
asymptotic upper bound. Thus $\mC(N)\sim N/(2\log N)$.
Taking $N=\lfloor(2\pm\varepsilon)n\log n\rfloor$ in
\eqref{eq:inverse}, with fixed $0<\varepsilon<1$, gives
$\FC(n)\sim 2n\log n$.

\point{Locating zero}
If a progression $A\subseteq B\cdot B$ has length $N\sim2n\log n$, then
$r(A)\le n\sim N/(2\log N)$. By \eqref{eq:gap}, $A$ contains zero
for large $n$. Write $A=b\{-L,\ldots,R\}$ and $T=\max(L,R)$.
Since $\pi(T)\le n$ and $T\ge M\sim n\log n$, the prime number
theorem gives $T\sim N/2$ and hence $L,R\sim N/2$.

\point{Counting the factors}
We claim that for all large $N$,
\begin{equation}\label{eq:sandwich}
 1+\gC(M)\le\mC(N)\le 1+\lfloor\sqrt M\rfloor+\gZ(M).
\end{equation}
Indeed, take a factor set of minimum size. By \eqref{eq:gap}
and $\mC(N)\sim N/(2\log N)$, its progression contains zero.
The longer side contains $u[T]$ for $u=b$ or $-b$. Remove zero
from the factor set and divide every remaining factor by a fixed
square root of $u$. The products now contain $[T]\supseteq[M]$.
This proves the lower bound, in fact with $\gC(T)$ in place of $\gC(M)$.

Conversely, start with an integer basis of size $\gZ(M)$.
Adjoin zero and the negatives of its members up to $\sqrt M$.
Every product representing an integer in $[M]$ uses a factor
at most $\sqrt M$, so both signs are now available. The resulting
product set contains $2M+1\ge N$ consecutive integers.
Since $\sqrt M=o(E(M))$, Proposition~\ref{prop:interval} gives
\begin{equation}\label{eq:min}
 \mC(N)=\pi(M)+\Theta(E(M)).
\end{equation}

\point{Returning to a fixed number of factors}
Write $x=p_n$ and $S(x)=x^{2/3}/\log x$. A change of $S(x)$ in
the length of one side changes the prime count by about $E(x)$.
Precisely, for any fixed $t>0$ put $M_t=\lfloor x-tS(x)\rfloor$.
The prime number theorem in short intervals
\cite[Corollary 1.3]{GM} gives
\begin{equation}\label{eq:short}
 \pi(M_t)=n-(t+o(1))E(x).
\end{equation}
Indeed, $x-M_t\sim tS(x)$ lies between $M_t^{3/5}$ and
$M_t^{0.99}$ for large $n$. This is the only use of primes in
short intervals.

For $t>27/2$, the upper bounds in \eqref{eq:cost} and
\eqref{eq:sandwich} give $\mC(2M_t+1)<n$, since $E(M_t)\sim E(x)$.
Thus a longest progression has length
$N=\FC(n)\ge 2x-(27+o(1))S(x)$, by letting $t$ decrease to $27/2$.

For this progression the longer side has $T\sim x$. Rescaling
as above gives $n-1\ge\gC(T)$. If $0<t<c_*$, then
$\gC(M_t)>n$ by \eqref{eq:cost} and \eqref{eq:short}. Hence
$T<M_t$ by monotonicity. Letting $t$ increase to $c_*$ yields
$T\le x-(c_*+o(1))S(x)$. It follows that
\begin{align}
 (2c_*+o(1))S(x)&\le 2x-\FC(n)\le (27+o(1))S(x),\label{eq:explicit}\\
 |L-R|&=2T-N+1\le(27-2c_*+o(1))S(x).\label{eq:imbalance}
\end{align}
This proves both assertions.
\end{proof}

\section{Covering an interval by pairwise products}\label{sec:second}
We prove Proposition~\ref{prop:interval}. There are two sources of
constraints on a basis $C$. Each prime up to $M$ must be a product of
two elements of $C$. In addition, every triple of distinct primes up
to $M^{1/3}$ must occur as a product of just two elements of $C$.
We need to add the two costs. Simply bounding each one separately
would only give the larger of the two.

\subsection{A bound for complex factors}
\begin{prop}\label{prop:cubic}
Let $C\subset\C^\times$ be finite, $[M]\subseteq C\cdot C$, and
$3\le m\le\pi(M)$. Write $T_m$ for the number of triples
$i<j<k\le m$ such that $p_ip_jp_k\le M$. Then
\begin{equation}\label{eq:cubic}
 |C|\ge\pi(M)-m+\frac{T_m}{m}.
\end{equation}
\end{prop}

For instance, take $m=\pi(M^{1/3})$. Then $T_m=\binom m3$, so
\eqref{eq:cubic} already gives
$\gC(M)\ge\pi(M)+(3/2+o(1))E(M)$. This is enough for the order
of the correction. We will count more triples to get $c_*$.

\begin{proof}
Let $p_1,\ldots,p_{\pi(M)}$ be the primes up to $M$ in increasing
order. There is a map
\[
 v:\langle C\rangle\longrightarrow\Q^{\pi(M)},\qquad
 v(uw)=v(u)+v(w),\qquad v(p_i)=e_i,
\]
where $e_i$ are the coordinate vectors. Indeed, tensor the group
$\langle C\rangle$ with $\Q$ to kill torsion and obtain a vector space.
The primes are linearly independent there, by unique prime
factorization. Extend their images to a basis and send the remaining
basis vectors to zero. This explains why no integrality of $C$ is
needed. For example, if $\sqrt 2$ and $3/\sqrt 2$ occur among the
factors and $M\ge3$, their images are $e_1/2$ and $e_2-e_1/2$.

For $u\in C$, encode the first $m$ coordinates as the linear form
\[
 L_u=\sum_{i=1}^m v(u)_i X_i,\qquad
 \mathcal U=\operatorname{span}_{\Q}\{L_u^2:u\in C\}.
\]
We will bound $\dim\mathcal U$ from both sides.

\point{Large primes give relations}
For each $i>m$ choose $u_i,w_i\in C$ satisfying $u_iw_i=p_i$.
Write $\delta_u$ for the standard basis vector of $\Q^C$ indexed
by $u$. The $\pi(M)-m$ vectors $\delta_{u_i}+\delta_{w_i}$ are
linearly independent, since the linear map $\delta_u\mapsto v(u)$
sends them to distinct coordinate vectors. Also $L_{u_i}=-L_{w_i}$.

Choose $t\in\Q^m$ with $L_u(t)\ne0$ whenever $L_u$ is a nonzero
form. Finitely many proper hyperplanes cannot cover $\Q^m$.
The linear map
\[
 \Q^C\longrightarrow\mathcal U,\qquad
 \delta_u\longmapsto L_u(t)L_u^2
\]
is onto. The factor $L_u(t)$ makes the expression change sign when
$L_u$ is negated. Thus the independent vectors just found lie in its
kernel. Rank--nullity gives
\begin{equation}\label{eq:Uupper}
 \dim\mathcal U\le |C|-\pi(M)+m.
\end{equation}

\point{Small primes give independent cubics}
For each of the $T_m$ triples choose $u,w\in C$ with
$uw=p_ip_jp_k$. Then
$L_u+L_w=X_i+X_j+X_k$. In expanding $(L_u+L_w)^3$, each term
contains $L_u^2$ or $L_w^2$ as a factor. Hence
\[
 (X_i+X_j+X_k)^3\in X_1\mathcal U+\cdots+X_m\mathcal U.
\]
These $T_m$ cubics are independent, since $X_iX_jX_k$ occurs
in just the cubic indexed by $\{i,j,k\}$, with coefficient $6$.
Thus $T_m\le m\dim\mathcal U$. Combining this with
\eqref{eq:Uupper} proves the claim.
\end{proof}

\begin{remark}[Comparison with the sphere argument]
For $m=\pi(M^{1/3})$ one can also deduce the order of the excess from
Zhelezov \cite[Lemma 3.5 and the proof of Theorem 1.1]{Z17}.

Round each coordinate of $v(u)$ to the nearest integer, leaving
half-integers unchanged in a tie. If two coordinates add to an integer,
so do their rounded values, with the same sum. Reduce modulo $3$,
using $2^{-1}$ for $1/2$. The resulting vectors still represent
the prime and triple targets as pairwise sums. Their projections
$D$ onto the first $m$ coordinates satisfy
$D+D\supseteq\{e_i+e_j+e_k:i<j<k\le m\}$ in $\F_3^m$.
Zhelezov's lemma gives $|D|\gg m^2$.

For each nonzero pair $\{z,-z\}$ meeting $D$, assign a fresh
basis vector to one member and its negative to the other. Assign zero
to zero. Map each $\delta_u$ to the vector assigned to its projected
label and extend linearly on $\F_3^C$. This map has rank at least
$(|D|-1)/2$ and kills all $\pi(M)-m$ large-prime relations. They
are independent since mapping each $\delta_u$ to its full reduced
vector sends them to distinct coordinate vectors. Hence
$|C|\ge\pi(M)-m+(|D|-1)/2$. The cubic proof works directly over $\Q$
and counts triples even when $m>\pi(M^{1/3})$.
\end{remark}

\subsection{An integer basis}
We include the construction of Erd\H{o}s \cite[Lemma II]{Erdos}
and the count of Chojecki \cite[Lemmas 2.2--2.3 and Proposition 2.4]{Cho}.

\begin{lemma}\label{lem:basis}
There is a set of positive integers $U$ with
$[M]\subseteq U\cdot U$ and
$|U|\le\pi(M)+(27/2+o(1))E(M)$.
\end{lemma}
\begin{proof}
Put $X=M^{1/3}$. Include all primes up to $M$, all positive integers
up to $M^{3/5}$ and all products in the two families below, where
$q,r$ range over primes and may coincide.
\[
 \{qr:q,r\le X\},\qquad
 \{qr:X<q\le M^{2/5},\ r\le M/q^2\}.
\]
For $m\le M$, a prime factor exceeding $M^{2/5}$ leaves a cofactor
at most $M^{3/5}$. Suppose all prime factors are at most $M^{2/5}$.
If at least three of them exceed $M^{1/5}$, let $p\ge q\ge r$ be
the three largest with multiplicity. Then $qr$ belongs to one of
the two displayed families, since $q^2r\le pqr\le M$, and
$m/(qr)\le M^{3/5}$.

If exactly two factors exceed $M^{1/5}$, set one of them aside.
If there are fewer, set none aside. When the remaining product is
at most $M^{3/5}$, it and the factor set aside (or $1$) suffice.
Otherwise multiply the remaining primes in decreasing order until
their product first reaches $M^{2/5}$. The product is at most
$M^{3/5}$ since only the first multiplier can exceed $M^{1/5}$.
Its complementary factor in $m$ is also at most $M^{3/5}$.

The first family costs at most
$\pi(X)(\pi(X)+1)/2\sim X^2/(2\log^2 X)$ entries. The second costs
at most
\[
 \sum_{\substack{X<q\le M^{2/5}\\ q\ {\rm prime}}}\pi(M/q^2)
       \sim \frac{X^2}{\log^2 X}.
\]
\clearpage
To estimate this sum, first restrict to $q\le AX$ with $A>1$ fixed.
This part, divided by
$X^2/\log^2 X$, tends by the prime number theorem to
$\int_1^A t^{-2}\,dt$. For larger $q$ in the sum,
$M/q^2\ge M^{1/5}$, so the tail is
$\ll(M/\log X)\sum_{q>AX,\ q\ {\rm prime}}q^{-2}
\ll X^2/(A\log^2 X)$ by partial summation. Let $A\to\infty$.
Since $X^2/\log^2 X=9E(M)$ and $M^{3/5}=o(E(M))$, the estimate follows.
\end{proof}

\subsection{The lower coefficient}
\begin{proof}[Completion of the proof of Proposition~\ref{prop:interval}]
Lemma~\ref{lem:basis} proves the upper bound. For the lower bound
we increase the cutoff for the small primes by a factor of five.
Set $X=M^{1/3}$ and $m=\pi(5X)$. The prime number theorem gives
\[
 T_m=\left(\frac{V}{6}+o(1)\right)\left(\frac X{\log X}\right)^3,
 \quad
 V=\operatorname{vol}\{(u,v,w)\in[0,5]^3:uvw\le1\}.
\]
Indeed, the count for each fixed box after division by $(X/\log X)^3$
tends to the volume of the box. Approximate the region from inside
and outside by finite unions of boxes, since its boundary has zero
volume. Repeated primes contribute $O(m^2)$ ordered triples, and
each distinct triple is counted six times.
Putting $u=5\e^{-a},v=5\e^{-b},w=5\e^{-c}$ gives
\[
 V=\frac{125}{2}\int_{3\log5}^\infty t^2\e^{-t}\,dt
   =1+3\log5+\frac92(\log5)^2.
\]
It follows from Proposition~\ref{prop:cubic} and $m\sim5X/\log X$ that
\begin{equation}\label{eq:const}
 \gC(M)\ge\pi(M)+(c_*+o(1))E(M),
 \qquad c_*=\frac{3V}{10}=5.245386\ldots .
\end{equation}
\end{proof}

\section{A matrix for a complex progression}\label{sec:matrix}
We turn to the rank gap in Theorem~\ref{thm:gap}. Write
\[
 A=\{a+bj:j\in[N]\},\qquad a,b\in\C,\quad b\ne0,\quad r=r(A).
\]
We seek a matrix that records both multiplicative relations and the
spacing of the terms.

\point{The model case}
When $A=[N]$, make a column for each $j$ and a row for each prime $p$.
Put $v_p(j)\log p$ in position $(p,j)$, where $v_p(j)$ is the exponent
of $p$ in $j$. Column $j$ sums to $\log j$. Add one row with entries
$\log(N/j)$ and every column now sums to $\log N$. For instance,
column $12$ records
\[
 2\log 2+\log 3+\log(N/12)=\log N\qquad(N\ge12).
\]
The prime rows record multiplicative relations. They also record
spacing. If two integers have large entries in the same row, a
large power of the corresponding prime divides their difference.

We will preserve these two properties for a complex progression.
The product formula gives a nonnegative matrix $W$ with a common
column sum $H$ and rank at most $r+1$. Low rank limits the sum
of the largest entries in all rows. Spacing limits how much can
remain in the rows after those entries are removed. Together these
bounds force the rank to be large. For another use of the
product formula to bound multiplicative rank, see Lu
\cite[Sections 1 and 3]{Lu}.

\begin{lemma}[{Riazanov and Vyalyi \cite[Theorem 4.3]{RV}}]\label{lem:max}
Let $W=(w_{ij})$ be a finite nonnegative real matrix of rank $s$
with at least one column. If each column has sum $H$, then
\begin{equation}\label{eq:max}
 \sum_i\max_j w_{ij}\le sH.
\end{equation}
\end{lemma}
\begin{proof}
The cited theorem takes $H=1$. Lavi \cite[Section 3.3]{Lavi}
gives a deduction from Fan and Hoffman \cite[Theorem 1.3]{FH}.
Here is a direct proof. We may assume $s>0$.
Choose an $s$ by $s$ minor of largest absolute
determinant. Its $s$ columns, taken in full, form a basis of the
column space. Write any column in this basis. By Cramer's rule on
the selected rows, each coefficient has absolute value at most one,
since replacing one column cannot increase the absolute determinant.
Nonnegativity now bounds every entry by the sum of the $s$ basis
entries in its row. Sum the resulting bounds on the row maxima.
\end{proof}

\subsection{Removing the common factor}
Set $\xi=-a/b$, so that $a+bj=b(j-\xi)$. Write
$\I=\{j\in[N]:j\ne\xi\}$ and $m=|\I|\ge N-1$.
The integer multiplicative relations among the $m$ nonzero terms
form a lattice of rank $m-r$. The relations in which the exponents
sum to zero form a sublattice of rank at least $m-r-1$. They satisfy
\begin{equation}\label{eq:balanced}
 \sum_{j\in\I}c_j=0,\qquad \prod_{j\in\I}(j-\xi)^{c_j}=1,
 \qquad c_j\in\Z.
\end{equation}
The zero sum cancels $b$, even if $b$ is transcendental.
If $\xi$ is transcendental, clear the negative exponents and use
unique factorization of the distinct linear factors $j-X$.
Every $c_j$ is zero, so $r\ge m-1$.

\subsection{The matrix for an algebraic shift}
Suppose that $\xi$ is algebraic. Let $P\in\Z[X]$ be its primitive
irreducible polynomial of degree $d$, with positive leading coefficient
$c$. Write $\rho_1,\ldots,\rho_d$ for the complex roots of $P$.
For each rational prime $p$, write $\rho_{p,1},\ldots,\rho_{p,d}$
for its roots in an algebraic closure of $\Q_p$. Normalize the
valuation by $v_p(p)=1$ and $v_p(0)=+\infty$. It satisfies
$v_p(uv)=v_p(u)+v_p(v)$ and $v_p(u+v)\ge\min\{v_p(u),v_p(v)\}$,
with equality in the latter when the valuations differ.
Write $x_+=\max(x,0)$.

Give each $j\in\I$ a column. Its entries in the infinite and finite
rows, respectively, are
\begin{align}
 w_{\infty,i,j}
 &=\frac1d\log\frac{N+|\rho_i|}{|j-\rho_i|},
   &&1\le i\le d,\label{eq:inf}\\
 w_{p,i,j}
 &=\frac{\log p}{d}\bigl(v_p(j-\rho_{p,i})\bigr)_+,
   &&1\le i\le d,\quad p\text{ prime}.\label{eq:fin}
\end{align}
They are well-defined since $P(j)\ne0$. Every entry is nonnegative.

\begin{lemma}\label{lem:matrix}
Only finitely many rows are nonzero. After discarding zero rows,
the matrix $W$ has real rank $s\le r+1$ and constant column sum
\begin{equation}\label{eq:H}
 H=\frac1d\left(\log c+\sum_{i=1}^d\log(N+|\rho_i|)\right)
 \ge\log N.
\end{equation}
In particular, $|P(j)|\le \exp(dH)$ for $1\le j\le N$.
\end{lemma}
\begin{proof}
For $j\in\I$, primitivity gives
\begin{equation}\label{eq:gauss}
 v_p(P(j))=\sum_{i=1}^d \bigl(v_p(j-\rho_{p,i})\bigr)_+.
\end{equation}
To verify this for a nonmonic polynomial, recall that the minimum
valuation of the coefficients is additive under multiplication.
Indeed, divide each factor by a coefficient of least valuation and
reduce modulo the maximal ideal. The product of the nonzero reductions
is nonzero.
Applying this observation to the factorization of $P$ gives
\[
 0=v_p(c)+\sum_i\min(0,v_p(\rho_{p,i})).
\]
When $v_p(\rho_{p,i})<0$, the valuation of $j-\rho_{p,i}$ equals
$v_p(\rho_{p,i})$ for every integer $j$. This proves
\eqref{eq:gauss} by cancellation.

Thus only primes dividing $\prod_{j\in\I}P(j)$ contribute. The finite rows in
a column sum to $\log|P(j)|/d$ by prime factorization. Adding
\eqref{eq:inf} cancels this dependence on $j$ and gives \eqref{eq:H}.
The bound for $|P(j)|$ also follows directly from the factorization
over $\C$.

Every relation \eqref{eq:balanced} remains valid with $\xi$ replaced
by any complex or $p$-adic root of $P$, by the corresponding embedding
of $\Q(\xi)$. Taking logarithms of absolute values or taking valuations
shows that the relation vector lies in the kernel of $W$.
The constants in \eqref{eq:inf} cancel by the zero sum of the
exponents. In \eqref{eq:fin} taking positive parts leaves an integral
root's row unchanged and makes a nonintegral root's row identically
zero. The kernel therefore contains at least $m-r-1$ independent
rational vectors. Their independence persists over $\R$.
\end{proof}

\point{A relation in one row}
Take $\xi=\sqrt2$ and $N\ge10$. The identity
\[
 (1-\sqrt2)^2(10-\sqrt2)=(2-\sqrt2)(3-\sqrt2)^2
\]
holds since both sides equal $34-23\sqrt2$. On columns $1,2,3,10$
the relation vector is $(2,-1,-2,1)$. Take the root of $X^2-2$
that reduces to $3$ modulo $7$. In units of $(\log 7)/2$ its row
on those columns is $(0,0,1,2)$, since $3^2-2=7$ and
$10^2-2=2\cdot7^2$. Its dot product with the relation vector is zero.

\section{How much can remain in a row?}\label{sec:tails}
We will later delete exceptional columns, so let $\J\subseteq\I$ be
any nonempty set of columns. Fix an integer $h\ge1$. On $\J$ keep
the $h$ largest entries of each finite row (all if fewer) and the
largest entry of each infinite row. Break ties arbitrarily.
Write $E_h(\J)$ for the sum kept. Lemma~\ref{lem:max} gives
\begin{equation}\label{eq:Ehupper}
 E_h(\J)\le h sH.
\end{equation}
For a lower bound we estimate the omitted entries by spacing.

\subsection{Finite rows}\label{sec:finite}
In a row above $p$, write $t_j=(v_p(j-\rho_{p,i}))_+$.
The values $t_j$ can be fractional. Round each up by counting one
unit for every integer $\ell\ge1$ with $t_j>\ell-1$.
If $t_j,t_k>\ell-1$, then $v_p(j-k)>\ell-1$. Thus the indices
counted at level $\ell$ lie in one residue class modulo $p^\ell$.
There are at most $\lceil N/p^\ell\rceil$ of them. If any omitted
entry reaches this level, so do all $h$ retained entries. Hence
\[
 \sum_{j\ \mathrm{omitted}}t_j
 \le\sum_{\ell\ge1}\left(\left\lceil\frac N{p^\ell}\right\rceil-h\right)_+.
\]
Multiplying by $(\log p)/d$ and summing over the $d$ roots at each
prime bounds the total omitted from the finite rows by
\begin{align}
 D_h(N)
 &=\sum_{p}\sum_{\ell\ge1}\log p
      \left(\left\lceil\frac{N}{p^\ell}\right\rceil-h\right)_+
       \notag\\
 &=\log((N-1)!)-\sum_{u=1}^{h-1}\psi((N-1)/u),
 \qquad \psi(x)=\sum_{p^\ell\le x,\,\ell\ge1}\log p.
 \label{eq:Dh}
\end{align}
For the identity, use $\lceil N/q\rceil=1+\lfloor(N-1)/q\rfloor$.
Summing the floors gives the logarithm of the factorial. Each of the
first $h-1$ levels of a floor that is reached removes one $\log p$.
For fixed $h$, the prime number theorem and Stirling's formula give
\begin{equation}\label{eq:DhAs}
 D_h(N)=N\bigl(\log N-1-\hh_{h-1}+o(1)\bigr),
 \qquad \hh_u=\sum_{v=1}^u \frac1v,\quad \hh_0=0.
\end{equation}

\subsection{Infinite rows}
For a complex root $\rho_i$, put $u_i=\log(1+|\rho_i|/N)$.
Discard the closest index in $\J$ and order the remaining indices
by increasing distance from $\rho_i$. The $k$th distance in this
order is at least $k/2$, since a disk of radius $t$ contains at most
$2t+1$ integers. Thus the omitted sum in this row is at most
\[
 \frac1d\sum_{k=1}^{N}\log\frac{2(N+|\rho_i|)}{k}
 \le\frac Nd(1+\log 2+u_i).
\]
Extending the sum to $N$ only adds positive terms.
This omitted sum is also at most $4N/d$. For $|\rho_i|\le2N$
use $u_i\le\log 3$. Otherwise each ratio in \eqref{eq:inf}
is at most $3$. Put $Z=H-\log N$. Since $d^{-1}\sum_i u_i\le Z$,
the total omitted from the infinite rows is at most
\begin{equation}\label{eq:arch}
 N\min\{4,1+\log 2+Z\}.
\end{equation}

\subsection{Two consequences}
The estimates give the basic inequality
\begin{equation}\label{eq:account}
 |\J|H\le E_h(\J)+D_h(N)+N\min\{4,1+\log 2+Z\}.
\end{equation}
First, suppose $r=O(N/\log N)$. Taking $h=1$ and $\J=\I$ gives
$(N-1-s)H\le\log((N-1)!)+4N$. Hence
\begin{equation}\label{eq:smallH}
 H=\log N+O(1).
\end{equation}
Second, under the same rank assumption, suppose $N-|\J|=o(N/\log N)$.
Then $|\J|H=NH-o(N)$. Use the second expression in
\eqref{eq:arch} and substitute \eqref{eq:DhAs} into \eqref{eq:account}.
The $NZ$ terms cancel, leaving
\begin{equation}\label{eq:Ehlower}
 E_h(\J)\ge\bigl(\hh_{h-1}-\log 2-o(1)\bigr)N.
\end{equation}
The errors do not depend on the degree or the coefficients of $P$.

\begin{cor}\label{cor:rank}
The nonzero terms of every complex arithmetic progression of length
$N$ have multiplicative rank
\[
 r\ \ge\ \left(\frac{11/6-\log 2}{4}-o(1)\right)\frac N{\log N}.
\]
In particular $\FC(n)=\Theta(n\log n)$. The upper bound $O(n\log(2n))$
also holds for progressions in the union of all positive powers
$B^k=\{b_1\cdots b_k:b_i\in B\}$, for $|B|=n$.
\end{cor}
\begin{proof}
We may take $r\le N/\log N$ and $\xi$ algebraic, since otherwise
the rank bound is immediate for large $N$.
Take $h=4$, $\J=\I$ in \eqref{eq:Ehlower}, then use
\eqref{eq:Ehupper}, $s\le r+1$, and \eqref{eq:smallH}.
All nonzero products belong to one group of rank at most $n$.
Inverting the bound for $N/\log N$ gives the claimed upper bound,
and \eqref{eq:signed} gives the lower bound for two factors.
\end{proof}

\section{A sharper estimate for rows at large primes}\label{sec:degree}
The preceding argument gives a coefficient of about $0.285$ in the
rank bound. We need a coefficient greater than $1/2$ for progressions
avoiding zero. The loss comes from bounding the $h$ largest entries
of each row by $h$ copies of its maximum. To improve this, we will
control the maxima as before and count the other entries by using
the intersections of the row supports.

We now prove \eqref{eq:gap}. Suppose to the contrary that along a
sequence of progressions with $N\to\infty$,
\begin{equation}\label{eq:counter}
 0\notin A,\qquad r=r(A)\le 0.51\,N/\log N.
\end{equation}
The shift $\xi$ is algebraic by Section~\ref{sec:matrix}, and all $N$
columns are present. Recall that $s=\rk W\le r+1$ and
$H=\log N+O(1)$ by \eqref{eq:smallH}.

\subsection{Rational shifts}
If $d=1$, write $P(X)=cX+c_0$ in lowest terms. By \eqref{eq:H}
and \eqref{eq:smallH}, $cN+|c_0|\le CN$ for an absolute constant
$C$. Thus $c\le C$ and $0<|P(j)|\le CN$.
Every prime $\sqrt{CN}<p\le N$ is coprime to $c$ for large $N$,
so $p$ divides some $P(j)$, $j\in[N]$.
Two such primes cannot divide the same $P(j)$.
The corresponding finite rows of $W$ are nonzero with disjoint
supports and are therefore independent. Consequently
\[
 r+1\ge s\ge\pi(N)-\pi(\sqrt{CN})=(1+o(1))N/\log N,
\]
contradicting \eqref{eq:counter}. Hence we can assume $d\ge2$.

\subsection{The estimate we need}
Put $Y=N/(\log N)^2$, so $Y^2>N$ for large $N$.
We will find a set of indices
$\J\subseteq[N]$ with $N-|\J|=o(N/\log N)$ such that
\begin{equation}\label{eq:goal}
 E_6(\J)\le \frac{37}{12}sH+o(N).
\end{equation}
To see why this is useful, compare with \eqref{eq:Ehlower}.
Since $\hh_5=137/60$, we would have
\[
 \liminf\frac{r\log N}{N}
 \ge \frac{12}{37}\left(\frac{137}{60}-\log 2\right)
 >\frac{19}{37}>0.51,
\]
where $\log 2<7/10$. This would contradict \eqref{eq:counter}.
The choice of six ensures that this numerical comparison is strict.

\point{A bound valid for every prime}
On $\J$, select an index $j_0$ where a given finite row is largest.
For $j\ne j_0$ with positive entry the ultrametric inequality gives
\begin{equation}\label{eq:nonmax}
 w_{p,i,j}\le\frac{\log p}d\,v_p(j-j_0)\le\frac{\log N}d.
\end{equation}
By Lemma~\ref{lem:max} the largest entries across all rows contribute
at most $sH$. We must estimate at most five more entries in each
finite row. By \eqref{eq:nonmax}, these entries at all primes $p\le Y$
contribute at most $5\pi(Y)\log N=o(N)$, since each prime has $d$
rows. For $p>N$ no row has two positive entries. We can therefore
focus on $Y<p\le N$.

\point{Why intersections matter}
The \emph{support} of a row is the set of columns on which it is
nonzero. A row with support of size $t\ge1$ contributes at most
$\min(5,t-1)$ positive entries beyond its maximum to $E_6(\J)$.
If a finite row is positive at $j$, then it is positive at $k\in\J$
exactly when $k\equiv j\pmod p$. For $p>Y$, distinct supported
indices have $v_p(j-k)=1$. At any one prime, two nonempty supports
are equal or disjoint. At different primes $p,p'>Y$ two supports
meet in at most one index, since $pp'>N$. Thus after grouping equal
supports at each prime we may apply Lemma~\ref{lem:sparse}, choosing
one original row per group. This keeps the rank at most $s$.
The weights account for the other rows.

\subsection{Counting rows that introduce a new coordinate}\label{sec:sparse}
Consider exposing the rows one at a time. If a row is the first
to be nonzero in some column, it increases the rank of the rows
seen so far. A row meeting several uncovered columns gives us more ways to
increase the rank. The following estimate makes this observation quantitative.

\begin{lemma}\label{lem:sparse}
Suppose a real matrix of rank at most $s$ has nonempty row supports
$S_1,\ldots,S_m$ with $|S_i\cap S_j|\le1$ for $i\ne j$.
Give the rows weights $0<y_i\le1/2$ such that
\[
 \sum_{i:\,j\in S_i} y_i\le1\quad\text{for every column }j.
\]
Then
\begin{equation}\label{eq:sparse}
 \sum_{i=1}^m\min(5,|S_i|-1)\frac{y_i}{1+y_i}\le\frac{25}{12}s.
\end{equation}
\end{lemma}
\begin{proof}
We choose rows one at a time, each meeting a column missed by all
earlier rows. Such rows are independent. Let $U$ be the columns
still uncovered, and call row $i$ active if $t_i=|S_i\cap U|>0$.
Selecting row $i$ changes $U$ to $U\setminus S_i$. It covers
all $t_i$ of its own remaining columns and at most one remaining
column of each other row.

\paragraph{How many rows can we choose?}
For a weight $y$, set $f_y(0)=0$. For $t\ge1$ define $f_y(t)$
by the recurrence
\begin{equation}\label{eq:score}
 y f_y(t)+t(1-y)\bigl(f_y(t)-f_y(t-1)\bigr)=y.
\end{equation}
Equivalently, for $z=y/(1-y)$,
\[
 f_y(t)=1-\prod_{j=1}^t(1+z/j)^{-1}.
\]
This function is increasing with decreasing increments, since
$f_y(t)-f_y(t-1)=z(1-f_y(t))/t$.

The sum $P(U)=\sum_i f_{y_i}(t_i)$ gives a lower bound for the
number of rows we can still choose. To prove this,
consider the decreases $P(U)-P(U\setminus S_i)$ over all active
choices $i$, weighting each choice by $y_i$. Fix an active row $k$.
Choosing $k$ itself contributes $y_k f_{y_k}(t_k)$ to its weighted
loss. Each of the $t_k$ columns is in other rows of total weight
at most $1-y_k$. Each such choice reduces $t_k$ by just one.
Thus the weighted loss for row $k$ is at most
\[
 y_k f_{y_k}(t_k)+t_k(1-y_k)
      \bigl(f_{y_k}(t_k)-f_{y_k}(t_k-1)\bigr)=y_k.
\]
This explains the choice of \eqref{eq:score}. Inactive rows lose
nothing. Summing over $k$, the weighted average decrease is at
most one. Some active row therefore decreases $P$ by at most one.
Continue until no active rows remain, when $P=0$. Starting with
all columns, we obtain $\sum_i f_{y_i}(|S_i|)\le s$.

\point{The numerical bound}
Since $f_y$ has decreasing increments and $f_y(0)=0$,
\[
 f_y(t)\ge\frac{\min(5,t-1)}5\, f_y(6)\qquad (t\ge1).
\]
For $t\le6$ use $t/6\ge(t-1)/5$. To bound $f_y(6)$, note that
$0<z\le1$ and that the first two nonconstant coefficients of
$\prod_{j=1}^6(1+z/j)$ are $49/20$ and $203/90$. Hence
\[
 \left(1-\frac25z\right)\prod_{j=1}^6(1+z/j)
 \ge \left(1-\frac25z\right)\left(1+\frac{12}5z+2z^2\right)
 \ge 1+2z.
\]
The difference in the last comparison is $z^2(26/25-4z/5)\ge0$.
It follows that $f_y(6)\ge(12/5)z/(1+2z)=(12/5)y/(1+y)$.
Substituting this bound and summing over the rows gives
\eqref{eq:sparse}.
\end{proof}

Suppose each row meets $t$ columns and each column meets $q+1$
rows, with $q\ge1$. For a given row, the $t$ sets of $q$ other
rows in its columns are pairwise disjoint. With $y=1/(q+1)$, the
fraction $f_y(t)$ above is exactly the one in the selection lemma of
Tamo and Barg \cite[Lemma 2.1]{TB}. We need the freedom to vary
the weights from row to row.

If each column belongs
to at most $d-1$ supports for an integer $d\ge3$, take
$y_i=1/(d-1)$. Then $y_i/(1+y_i)=1/d$.
More generally, if weights $x_i>0$ have column sums at most one,
take $y_i=\min(x_i,1/2)$. Since
$x_i\le y_i/(1+y_i)+x_i^2$ (use $x_i-x_i^2\le1/4$ when $x_i>1/2$),
we have
\begin{equation}\label{eq:sparse-second}
 \sum_i\min(5,|S_i|-1)x_i\le\frac{25}{12}s+5\sum_i x_i^2.
\end{equation}
This form is useful when the sum of the squares is small.

\subsection{Which primes can have repeated supports?}
Let $\Delta=\disc(P)$. Separability gives $\Delta\in\Z\setminus\{0\}$.
The formula for the discriminant and the bound
$|\rho_i-\rho_k|\le(N+|\rho_i|)(N+|\rho_k|)$ give
\begin{equation}\label{eq:bad}
 \log |c\Delta|\le(2d-1)dH.
\end{equation}
Call $p$ good if $p\nmid c\Delta$, and bad otherwise.
At a good prime all $p$-adic roots are integral and have distinct
reductions in the algebraic closure of $\F_p$. Only roots reducing
to elements of $\F_p$ can give positive entries. Different roots
then have disjoint supports, and a positive valuation in \eqref{eq:fin}
equals $v_p(P(j))$ by \eqref{eq:gauss}.

After passing to a subsequence, either $d$ is a fixed integer at
least two or $d\to\infty$. We prove \eqref{eq:goal} separately in
these two cases. For fixed $d$ a sieve controls how many rows can meet a
column. For growing $d$ the discriminant controls the total weight
of roots with the same support.

\section{Removing exceptional columns in fixed degree}\label{sec:sieve}
Throughout this section $d\ge2$ is fixed. For each $j\in[N]$ let
\[
 k_j=\sum_{\substack{p>Y\\p\ {\rm good}}} v_p(P(j)).
\]
This counts the large good prime factors of $P(j)$ with multiplicity.
A column with $k_j\le d-1$ meets at most $d-1$ of these rows.
This is exactly the condition needed to use weights $1/(d-1)$
in degree at least three. In degree two it makes the supports disjoint.

\begin{lemma}\label{lem:sieve}
Under \eqref{eq:counter}, if $d\ge2$ is fixed along the sequence, then
\[
 \#\{j\in[N]: k_j\ge d\}=o(N/\log N).
\]
\end{lemma}
\begin{proof}
The polynomial may change with $N$. We first show why it must have
many roots modulo small primes. For a good prime $p$, let $\nu(p)$
be the number of roots of $P$ in $\F_p$. Of the $d$ rows at $p$,
at most $\nu(p)$ can contribute. The sum in one such row after
discarding its largest entry is at most
\[
 \frac{\log p}{d}\sum_{\ell\ge1}\left\lfloor\frac{N-1}{p^\ell}\right\rfloor
 \le\frac Nd\frac{\log p}{p-1}
\]
by the argument for \eqref{eq:Dh} with $h=1$. At a bad prime use the same bound for each of the $d$ rows. For $p>N$
nothing remains after the largest entry in each row is discarded.

On the other hand, these remaining finite entries have total at least
$NH-sH-4N\ge N\log N-O(N)$ by \eqref{eq:max} and \eqref{eq:arch}.
Comparing with the preceding upper bounds and using Mertens' estimate
$\sum_{p\le N}(\log p)/(p-1)=\log N+O(1)$ gives
\begin{equation}\label{eq:deficit}
 \sum_{\substack{p\le N\\ p\ {\rm good}}}
 \left(1-\frac{\nu(p)}d\right)\frac{\log p}{p-1}=O(1).
\end{equation}
This deduction uses the small rank assumption, so it is uniform even
for a varying polynomial.

Put $\lambda=\log\log N$ and let
\[
 U=(\log N)^{2d+2},\qquad V=N^{1/\lambda^2},\qquad
 \Pset=\{p:U<p\le V,\ p\text{ good}\}.
\]
If $k_j\ge d$, then $|P(j)|$ is divisible by a product of $d$ primes
greater than $Y$, counted with multiplicity. Removing those factors
leaves an integer at most
\[
 \frac{\exp(dH)}{Y^d}=O_d((\log N)^{2d})<U.
\]
Since $V<Y$, no prime of $\Pset$ can divide $P(j)$.

We bound the number of indices that avoid all these primes.
From \eqref{eq:deficit},
$\sum_{p\in\Pset}(d-\nu(p))/p=O_d(1/\log U)$.
By \eqref{eq:bad} the excluded bad primes in $(U,V]$ contribute
$o(1)$ to the sum of reciprocals. Mertens' estimate for that sum
therefore yields
\begin{equation}\label{eq:mu}
 \mu:=\sum_{p\in\Pset}\frac{\nu(p)}p
 =d(\log\log V-\log\log U)+O_d(1)
 =(d+o(1))\lambda.
\end{equation}

For completeness, take the even integer $K=2\lceil10d\lambda\rceil$.
For any subset $S\subseteq\Pset$, the Chinese remainder theorem
counts the indices at which every $p\in S$ divides $P(j)$ as
\[
 N\prod_{p\in S}\frac{\nu(p)}p
 +O\!\left(\prod_{p\in S}\nu(p)\right).
\]
Truncating inclusion--exclusion at $|S|\le K$ gives an upper bound.
The errors from replacing the counts by their main terms sum to
$O(\sum_{i=0}^K(dV)^i)=N^{o(1)}$.
The omitted part of the main terms has absolute value at most
$N\sum_{i>K}\mu^i/i!$. The number of surviving indices is thus at most
\[
 N\prod_{p\in\Pset}\left(1-\frac{\nu(p)}p\right)
 +N\sum_{i>K}\frac{\mu^i}{i!}+N^{o(1)}.
\]
The product is at most $\exp(-\mu)=(\log N)^{-d+o(1)}$.
For $i>K$, $i!\ge(i/\e)^i$ and \eqref{eq:mu} give
$\mu^i/i!\le(1/3)^i$ for large $N$. The tail is
$O(3^{-K})=o(1/\log N)$. Since $d\ge2$, the displayed upper bound
is $o(N/\log N)$, as required.
\end{proof}

\subsection{Applying the rank bound}
Delete the indices with $k_j\ge d$ and denote the remaining set
by $\J$. Lemma~\ref{lem:sieve} ensures $N-|\J|=o(N/\log N)$.
By \eqref{eq:bad} there are only $O_d(\log N)$ bad primes.

\point{Degree two}
Each retained column has $k_j\le1$. Hence the nonzero rows at good
primes $p>Y$ have disjoint supports on $\J$. There are at most $s$
such rows. For $p\le N$, every positive entry is $(\log p)/2$
because multiplicities are counted in $k_j$. Thus the six largest
entries in a row sum to at most $3\log N$. For $p>N$ there is at
most one positive entry and it is at most $H$. These rows contribute
at most $3sH$ in total.
There are at most $2(1+\pi(Y)+O(\log N))$ other rows, including
the infinite ones. Each contributes at most $6H$. Hence
\[
 E_6(\J)\le3sH+o(N),
\]
which gives \eqref{eq:goal} in this case.

\point{Degree at least three}
The maxima of all rows contribute at most $sH$. By
\eqref{eq:nonmax}, the additional entries at primes $p\le Y$
and bad primes contribute $o(N)$ in total.
At good primes $Y<p\le N$ take the nonempty row supports $S_i$ on
$\J$. Each column belongs to at most $d-1$ of them.
Apply Lemma~\ref{lem:sparse} with $y_i=1/(d-1)$.
Since each entry after the largest is at most $(\log N)/d$,
\[
 E_6(\J)
 \le sH+\frac{\log N}{d}\sum_i\min(5,|S_i|-1)+o(N)
 \le sH+\frac{25}{12}s\log N+o(N).
\]
Since $H\ge\log N$, this proves \eqref{eq:goal} for every fixed degree.

\section{Controlling repeated supports in growing degree}\label{sec:gap}
Now suppose $d\to\infty$. Retain all columns, so $\J=[N]$.
We need no bound on how fast the degree grows. We group the rows
at a given prime by their supports and show that the discriminant
controls the resulting weights.

\subsection{Weights for roots with the same reduction}
At each $Y<p\le N$ group together the rows with a common nonempty
support $S$. Ignore supports of size one, which contribute nothing
beyond their maxima. Write $G$ for a group of root indices, $S_G$
for its support, and $p_G$ for its prime. For $p=p_G$ put
\begin{equation}\label{eq:weights}
 a_{p,i}=\min\{1,v_p(j-\rho_{p,i})\}\quad(i\in G,\ j\in S_G),
 \qquad x_G=\frac{\log p}{dH}\sum_{i\in G} a_{p,i}.
\end{equation}
The number $a_{p,i}\in(0,1]$ is independent of $j\in S_G$.
Indeed, $v_p(j-j')\ge1$ for $j,j'\in S_G$, so the two valuations
agree whenever one of them is less than one.
If $a_{p,i}<1$, the valuation is constant on $S_G$.
If $a_{p,i}=1$, at most one valuation exceeds one, since
$p^2>N$. Thus after a largest entry is removed, every remaining
positive entry in row $(p,i)$ equals $a_{p,i}(\log p)/d$.

At each $j\in S_G$, the group of rows contributes at least $Hx_G$
to column $j$. Hence $\sum_{G:\, j\in S_G} x_G\le1$ for each $j$.
Taking one row per group, we obtain a matrix of rank at most $s$ to
which \eqref{eq:sparse-second} applies. Lemma~\ref{lem:max} bounds one maximum in each original row, giving
\begin{align}
 E_6([N])
 &\le sH + H\sum_G \min(5,|S_G|-1)x_G+o(N)\notag\\
 &\le \frac{37}{12}sH+5H\sum_G x_G^2+o(N).
 \label{eq:almost}
\end{align}
The $o(N)$ term accounts for the primes $p\le Y$.

\subsection{Bounding the sum of squares}
We claim that for each $Y<p\le N$,
\begin{equation}\label{eq:localdisc}
 \sum_{G:\,p_G=p}\left(\sum_{i\in G}a_{p,i}\right)^2
 \le d+v_p(\Delta).
\end{equation}
The diagonal terms sum to at most $d$. For a pair $i,k$ in the same
group, apply the ultrametric inequality at a common index to get
\begin{equation}\label{eq:pair}
 a_{p,i}a_{p,k}\le\min(a_{p,i},a_{p,k})
 \le v_p(\rho_{p,i}-\rho_{p,k}).
\end{equation}
We must check that nonintegral roots elsewhere cannot cancel these
terms in the discriminant. Write
$\eta_i=\min(0,v_p(\rho_{p,i}))$. As in the proof of
Lemma~\ref{lem:matrix}, $v_p(c)=-\sum_i\eta_i$.
Consequently
\[
 v_p(\Delta)
 =2\sum_{i<k}\bigl(v_p(\rho_{p,i}-\rho_{p,k})-\eta_i-\eta_k\bigr).
\]
Every summand in parentheses is nonnegative, by the ultrametric
inequality. Both $\eta_i$ and $\eta_k$ vanish for pairs in
\eqref{eq:pair}, since any root with nonempty support is integral.
The formula therefore bounds all cross terms in \eqref{eq:localdisc}.

Multiplying \eqref{eq:localdisc} by $(\log p)^2/(dH)^2$ and summing,
we conclude from \eqref{eq:bad} that
\begin{align*}
 \sum_G x_G^2
 &\le \frac{\log N}{d^2H^2}
   \left(d\sum_{p\le N}\log p+\log|\Delta|\right)\\
 &\ll \frac{N}{d\log N}+1
 =o(N/\log N).
\end{align*}
Here the last step uses $d\to\infty$. As $H=\log N+O(1)$,
\eqref{eq:almost} proves \eqref{eq:goal} in the remaining case.
This finishes the contradiction and the proof of
Theorem~\ref{thm:gap}.\hfill$\square$

\begin{remark}
The role of the discriminant is local. At a prime where several
roots fall in the same residue class, the corresponding rows need
not be independent. We count their common support only once and
use the discriminant to bound the squares of their combined weights.
No estimate for the distribution of splitting primes in a varying
number field is used.
\end{remark}

\clearpage
\section{Progressions in multiplicative groups and higher products}\label{sec:powers}
Theorem~\ref{thm:gap} gives two exact consequences. Hajdu \cite{H}
and Hajdu and Luca \cite{HL} studied progressions in linear
combinations of elements of groups of finite rank. For a single
group with zero adjoined, the maximum has a simple form.

\begin{cor}\label{cor:groups}
For all sufficiently large $r$, the maximum length of an arithmetic
progression contained in $\Gamma\cup\{0\}$, over multiplicative
subgroups $\Gamma\subseteq\C^\times$ of rank at most $r$, is exactly
\[
 2p_{r+1}-1.
\]
\end{cor}
\begin{proof}
Theorem~\ref{thm:gap} gives $\pi(\lfloor N/2\rfloor)\le r$, hence
$N\le2p_{r+1}-1$, whenever $N$ is large. For equality take the group
generated by $-1$ and the first $r$ primes. Adjoining zero then gives
all integers strictly between $-p_{r+1}$ and $p_{r+1}$.
\end{proof}

The rank result also gives exact answers when the number of factors
can be chosen freely. Here it matters whether the number of factors
must be the same for every term. Write
$B^h=\{b_1\cdots b_h:b_i\in B\}$ and let $\ell(S)$ denote the
largest length of an arithmetic progression in $S$.

\begin{cor}\label{cor:powers}
For all sufficiently large $n$, with $B\subseteq\C$ and $|B|=n$,
\[
 \max_{B,\,h\ge1}\ell(B^h)=2p_{n-2}-1,\qquad
 \max_B\ell\!\left(\bigcup_{h\ge1}B^h\right)=2p_{n-1}-1.
\]
\end{cor}
\begin{proof}
For either upper bound it suffices to treat a progression at least
as long as the proposed maximum. Its rank is at most $n$. By
Theorem~\ref{thm:gap} and the prime number theorem, it must contain
zero, so $0\in B$. It must also extend on both sides of zero.
Otherwise the ratios on its single side would contain $[N-1]$ and
$\pi(N-1)>n$ for large $n$.

Write the progression as $b\{-L,\ldots,R\}$, $L,R\ge1$, and
$T=\max(L,R)$. The group generated by ratios of nonzero terms
contains both $-1$ and every prime up to $T$.
Any group generated by $k$ elements and containing $-1$ has rank
at most $k-1$, since squaring an expression for $-1$ gives a
nontrivial relation. For the union of powers we may use the $n-1$
elements of $B\setminus\{0\}$ as generators. For a fixed $h$ we may
fix $u\in B\setminus\{0\}$ and use only the $n-2$ ratios $v/u$ with
$v\in B\setminus\{0,u\}$, since the factors $u^h$ cancel. Thus
$\pi(T)\le n-2$ in the union and $\pi(T)\le n-3$ for a fixed $h$.
Use $N\le2T+1$ to obtain both upper bounds.

For the union take $B=\{0,-1,p_1,\ldots,p_{n-2}\}$. Prime
factorization gives every integer of absolute value below $p_{n-1}$,
using $(-1)^2$ for $1$. For a common length of product take
$B=\{0,1,-1,p_1,\ldots,p_{n-3}\}$. Every integer of absolute value
below $p_{n-2}$ can be represented with the same number of factors
by padding the finitely many representations with $1$.
\end{proof}

\point{An open question}
Does $(2p_n-\FC(n))\log p_n/p_n^{2/3}$ tend to a limit?
Equation~\eqref{eq:explicit} puts its lower and upper limits in
$[2c_*,27]$. The two bounds in \eqref{eq:sandwich} show that it
would suffice to obtain the same asymptotic coefficient for the
excess over $\pi(M)$ in both interval problems.

\clearpage
\pdfbookmark[1]{References}{paper.references}

\end{document}